\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,float}
\usepackage[margin=0.94in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Certified bit-flip thresholds for the concatenated Steane code},pdfauthor={Yan Ru Pei},pdfkeywords={quantum error correction, concatenated Steane code, maximum-likelihood decoding, Blackwell order, Nishimori point}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\BSC}{\operatorname{BSC}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Certified bit-flip thresholds for the\\concatenated Steane code}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 10, 2026}
\begin{document}
\maketitle
\begin{center}\small\href{https://doi.org/10.5281/zenodo.25041834}{doi:10.5281/zenodo.25041834}\end{center}
\begin{abstract}
We enclose both operational thresholds for optimal decoding of independent bit flips on the
concatenated $[[7,1,3]]$ Steane code with perfect syndromes. The logical error
tends to zero for physical error rates $p\le 0.10960$ and to $1/2$ for
$0.10968\le p\le1/2$. The unresolved interval lies strictly below the
entropy prediction $H_2(p)=1/2$. The proof propagates upper and lower bounds
on the complete logical channel and verifies both endpoints by integer
arithmetic at depth 16. For arbitrary binary memoryless symmetric input
channels we also give a sharp failure criterion. A mean absolute posterior
bias of at most $1/2$ implies asymptotic error $1/2$, except for the
half-erasure channel, whose error stays $1/4$.
\end{abstract}

\section{The two operational thresholds}
After $k$ concatenations the Steane code encodes one qubit into $7^k$
physical qubits \cite{steane}. Suppose each physical qubit suffers an
independent $X$ error with probability $p\in[0,1/2]$. Given the entire
noiseless syndrome, the maximum-likelihood decoder chooses the more
probable of the two logical $X$ cosets. Let $e_k(p)$ be its probability of
choosing the wrong coset. The two limiting regimes define
\[
 p_{\rm good}=\sup\{p:e_k(p)\to0\},\qquad
 p_{\rm bad}=\inf\{p:e_k(p)\to1/2\}.
\]
English et al.\ \cite[\S II.3, Eqs.~(17)--(19), and Result~1]{english}
derive the entropy prediction $H_2(p)=1/2$ from the principal Boltzmann
factor in a replica calculation for zero-rate electric--magnetic symmetric
CSS codes. Here $H_2$ is binary entropy in bits. They present this prediction
as an approximation for disordered systems and report finite-size scaling for
the concatenated Steane code in their Fig.~10(b). Can the optimal bit-flip
transition reach the predicted value $H_2^{-1}(1/2)=0.1100278644\ldots$?

\begin{theorem}\label{th:main}
For $p\le0.10960$, $e_k(p)\to0$. For $0.10968\le p\le1/2$,
$e_k(p)\to1/2$. Both operational thresholds satisfy
\[
 0.10960<p_{\rm good}\le p_{\rm bad}<0.10968<H_2^{-1}(1/2),
\]
where the inverse is on $[0,1/2]$.
\end{theorem}
The enclosure has width $0.00008$, improving the width $0.00015$ in the
first version \cite{v1}. Equality of the two thresholds remains open.
A block's hard decision loses the confidence information needed at the next
level. We retain its posterior bias, bound the resulting channel by finite
channels above and below it in information content, and iterate each bound
until an analytic convergence test applies. The same channel comparison
also identifies the unique fixed exception at the boundary of a sharp
mean-bias failure criterion (Theorem~\ref{th:mean}).
\section{The exact soft channel}
Poulin's decoder passes the posterior logical coset probabilities between
blocks and implements exact maximum-likelihood decoding on the concatenation
tree \cite{poulin}. Poulin's numerical Steane estimates concerned depolarizing
noise. Under pure bit flips the message has one reliability parameter,
retained together with its hard estimate. Fixed block-recovery coding
maps \cite{rahn} describe a different decoder when they discard this information.

A binary memoryless symmetric channel may be represented by a reliability
label $R\in[0,1]$ independent of the input, and a hard output wrong with
conditional probability $(1-R)/2$. Thus its ML error is $(1-\E R)/2$.
Label the seven sites by the nonzero $x\in\F^3$, the columns of the
Hamming parity-check matrix $H$. The simplex stabilizer is the kernel
of $E\mapsto(HE,\sum_x E_x\bmod2)$: its generators are the three rows
of $H$, which are even and mutually orthogonal, and the augmented
matrix has rank four. For a fixed syndrome, the parity $L$ therefore labels
the two logical cosets. Subtracting the seven hard estimates from the
data shifts both syndrome and parity by known quantities. The residual
bits are independent, with biases $r_x$, conditional on their labels.

For $f,s\in\F^3$, define
\begin{align}
 a_f&=\prod_{f\cdot x=1}r_x, &
 b_f&=\prod_{f\cdot x=0}r_x, \nonumber\\[-1pt]
 A_s&=\sum_f(-1)^{f\cdot s}a_f, &
 B_s&=\sum_f(-1)^{f\cdot s}b_f. \label{eq:fourier}
\end{align}
All products run over nonzero sites. Fourier inversion of
$\mathbf1_{\{HE=s\}}$, first alone and then multiplied by $(-1)^L$,
gives $\Pr(s,L=\ell\mid r)=(A_s+(-1)^\ell B_s)/16$.
The one-level channel $\Phi(W)$ draws seven iid labels from $W$ and
emits reliability $|B_s|/A_s$ with probability $A_s/8$; zero-mass
outcomes are omitted. This rule retains the entire posterior.

To see that $\Phi$ preserves degradation, encode a uniform logical bit $u$
as a uniform simplex word plus $u\mathbf1$, and send the seven coordinates
through independent copies of $W$. Conditional on the labels, the
hard output words with the same syndrome and parity differ by a simplex
word, so they have equal likelihood. Their sufficient statistic is the
syndrome together with their parity, with posterior bias magnitude above.
Replacing each copy of $W$ by a garbling therefore garbles this logical
channel. In particular, increasing $p$ in $[0,1/2]$ cannot reduce $e_k(p)$.

\begin{lemma}[Two basins]\label{lem:basin}
If a finite level has mean reliability $t\le1/3$, subsequent optimal
errors tend to $1/2$. If it has $q=(1-t)/2<1/21$, they tend to zero.
\end{lemma}
\begin{proof}
At the next level, $t'=\E\sum_s|B_s|/8\le \E\sum_f b_f=t^7+7t^3$.
The seven nonzero $f$ give lines of three sites. For $t\le1/3$ the
multiplier is at most $7/9+1/729<1$. For the other direction, keep
the iid hard estimates and correct any single errored child at each
subsequent block. The union bound over pairs yields $q'\le21q^2$,
which iterates to zero for $q<1/21$. ML performs at least as well.
\end{proof}

\section{A sharp failure criterion for symmetric channels}
Write $W\preceq V$ if a stochastic operation on the output of $V$ produces
$W$. Write $t(W)=\E R$ for its mean absolute posterior bias and $E_t$ for
the erasure channel that reveals the input with probability $t$. Channel
equality below means statistical equivalence. Lee and Yoshida
\cite[Sec.~III.2]{lee} give the erasure threshold $1/2$ for the concatenated
seven-qubit code. We use the erasure experiment to control every binary
memoryless symmetric channel of the same mean, including the boundary.

\begin{theorem}\label{th:mean}
Let $W$ be a binary memoryless symmetric channel used independently at
the leaves, and write $t=t(W)$. If $t<1/2$, the optimal logical error
tends to $1/2$. At $t=1/2$ the same holds for every $W$ except $E_{1/2}$,
which is fixed and has logical error $1/4$ at every depth.
The open cutoff is sharp since $E_t$ converges to perfect information
for every $t>1/2$. All channels of a given mean $t$ converge to perfect
information if and only if $t>1-2p_{\rm good}$.
\end{theorem}

\begin{proof}
For every canonical bias law $\mu$ of mean $t$,
\[
 \BSC((1-t)/2)\preceq W\preceq E_t.
\]
Discarding the reliability label gives the first inequality. To obtain
$W$ from $E_t$, on a reveal sample the label from $r\,d\mu(r)/t$ and
return the revealed input. On an erasure sample it from
$(1-r)d\mu(r)/(1-t)$ and return a fair sign. At $t=0,1$ only the
positive-probability branch is needed.

In the random coset encoder, projecting the two affine cosets onto a
known set of coordinates gives either identical or disjoint cosets.
The input is determined exactly when the known set supports an odd
vector orthogonal to the simplex code. The odd words of its dual Hamming
code are the seven Fano lines and the all-ones word. Thus a determining set
is one that contains a line. By size $0,\ldots,7$ the counts are
$(0,0,0,7,28,21,7,1)$, also reported by Song and Cao for uncorrectable
erased sets \cite[Supplementary Note~10.6]{song}. In particular,
$\Phi(E_t)=E_{F(t)}$, where, writing $u=t(1-t)$,
\begin{align*}
 F(t)&=7t^3-21t^5+21t^6-6t^7,\\
 F(t)-t&=u(2t-1)(1+3u+3u^2).
\end{align*}
Iteration tends to zero below $1/2$, to one above it, and fixes $1/2$.
Degradation transfers the failure conclusion to every $W\preceq E_t$.

It remains to distinguish channels at $t=1/2$. Given the seven
reliabilities $r_x$, draw independent Bernoulli variables $Z_x$ with
means $r_x$. Each $B_s$ in \eqref{eq:fourier} is multiaffine, so
$|B_s(r)|\le\E[|B_s(Z)|\mid r]$. Summing over $s$, dividing by eight
and averaging gives $t(\Phi(W))\le F(t)$. If all seven $r_x$ are
interior, every Boolean corner has positive conditional probability.
At the corner supported on the line perpendicular to $f\ne0$, the
only surviving coefficient of $B_s$ is $(-1)^{f\cdot s}$.
For any fixed $s\ne0$ both signs occur. The absolute-value inequality
is then strict. If $\mu((0,1))>0$, all seven labels are interior with
positive probability. One step therefore sends the mean strictly below
$1/2$. The only remaining bias law of mean $1/2$ is that of $E_{1/2}$.

Finally, all channels of mean $t$ succeed exactly when their least
informative member, $\BSC((1-t)/2)$, succeeds. The BSC success set is
downward closed. It is relatively open because success eventually
satisfies the strict finite-depth test of Lemma~\ref{lem:basin}, and
finite-depth error is continuous in the physical rate. Its supremum is
interior by Theorem~\ref{th:main}, which is proved independently below.
Hence the BSC succeeds precisely when $(1-t)/2<p_{\rm good}$.
\end{proof}

\section{Endpoint certificates}
At every level we maintain a finite channel below or above the exact
one in Blackwell order, following the channel-quantization principle
of Tal and Vardy \cite{tal}. Monotonicity of $\Phi$ composes the
comparisons. Appendix~\ref{sec:integer} constructs each comparison by
directed integer arithmetic. Table~\ref{tab:ends} gives the last step.

\begin{table}[H]
\centering
\begin{tabular}{@{}llrl@{}}
\toprule
Physical rate & Channel bound & Depth & $N$ in $t=N/2^{73}$\\
\midrule
$137/1250$ & degraded & 16 & 8924575405024571520877\\
$1371/12500$ & upgraded & 16 & 2797856382593468840306\\
\bottomrule
\end{tabular}
\caption{Mean reliabilities of the finite endpoint channels.}
\label{tab:ends}
\end{table}
\begin{proof}[Proof of Theorem~\ref{th:main}]
The degraded channel has mean greater than $19/21$,
and the upper channel has mean below $1/3$. Both strict inequalities
follow by integer comparison in Table~\ref{tab:ends}. Lemma~\ref{lem:basin}
therefore gives perfect recovery and complete loss at the two rates,
respectively. Monotonicity extends these conclusions to smaller and
larger rates. At finite depth $e_k(p)$ is a sum over syndromes of
minima of two polynomial coset masses. The strict basin inequalities
persist on neighborhoods of the endpoints by continuity.
Finally, with $a=1371$, $n=12500$, the exact comparison
$n^{2n}<2^na^{2a}(n-a)^{2(n-a)}$ gives $H_2(a/n)<1/2$.
\end{proof}

\begin{corollary}
Suppose each qubit has an independent Bernoulli $X$ component of rate
$p_X$ and an independent Bernoulli $Z$ component of rate $p_Z$, with
independence also between qubits. Then the probability of any logical
Pauli error under joint ML is $1-(1-e_k(p_X))(1-e_k(p_Z))$.
In particular, at equal rates it tends to zero for $p\le0.10960$
and to $3/4$ for $p\in[0.10968,1/2]$.
\end{corollary}
\begin{proof}
The concatenated CSS checks split into $X$-error and $Z$-error
syndromes. Self-duality gives the same one-component code in each.
The two priors are independent; conditioning on the two respective
syndromes leaves a product posterior on the logical classes. The largest
posterior probability of the pair is the product of the two individual
maxima; averaging over the independent syndromes proves the formula.
\end{proof}

\appendix
\section{The finite channel bounds}\label{sec:integer}

\paragraph{Initialization.}
For $p=a/n$, enumerate the 128 physical error patterns by syndrome
and parity. At level one the seven nonzero syndromes have a common
bias, so there are just two possible labels. Enumerate their $2^7$
assignments at the next level, summing over 128 error words for each.
This gives 28 biases with rational masses of denominator dividing $n^{49}$.
An independent enumeration sends the two uniform simplex cosets
through the children and computes the posterior from all output words.

Take $D=2^{17}$ for bias units and $P=2^{56}$ for mass units.
Starting from the exact second-level law, round each bias down on $D$ for
degradation or up for upgrade. Floor its mass on $P$. Replace the
missing mass by erasures in the lower channel or perfect observations
in the upper. An erasure can be produced by forgetting an observation.
A perfect observation can reproduce any missing binary symmetric observation
by sampling its label and applying the appropriate sign noise.

\paragraph{Arrangement count.}
Sort seven child labels and let $m_i$ be their multiplicities. Their
conditional law averages $7!/\prod_i m_i!$ distinct orders.
The triples $\{x\ne0:f\cdot x=0\}$ are the Fano lines. The 168 elements
of $\operatorname{GL}(3,2)$ permute the physical coordinates and
syndromes. Every line-preserving permutation is linear, since the third
point on the line through $x,y$ is $x+y$. Thus the $7!$ permutations
give 30 distinct line sets, with equally many representatives.
This remains valid for repeated labels since each order then has
$\prod_i m_i!$ preimages. For speed, we group the 30 designs further
whenever their assignments of equal labels differ by a linear
automorphism, and weight the representative by its group size.

\paragraph{Directed Fourier bounds.}
Set $S=2^{40}$. Compute the products in \eqref{eq:fourier} on scale $S$
and floor each nonconstant monomial before taking its signed transform.
The resulting integers $a,b$ differ from $SA_s,SB_s$ by at most 7 and 8:
$a$ has seven nonconstant quartics and an exact constant, and $b$ has seven
cubics and one seventh-degree term. In units of $1/(8S)$ the syndrome
mass is at least $L=\max(0,a-7)$ and its absolute bias moment is at least
$H=\max(0,|b|-8)$. If $L>0$, its conditional reliability is at most
$U/L$, with $U=\min(L,|b|+8)$. This uses both $L\le SA_s$ and
$|B_s|\le A_s$. A zero-$L$ row contributes no retained mass.

For upgrade, keep mass $L/(8S)$ at increased bias $U/L$. Given bracketing
grid numerators $l,u$ with $l/D\le U/L\le u/D$, split the row between
them. In units of $1/(8S)$ its two retained masses are
\[
 \left\lfloor\frac{uL-DU}{u-l}\right\rfloor\!,\qquad
 \left\lfloor\frac{DU-lL}{u-l}\right\rfloor.
\]
Their unrounded values have mean bias $U/L$, so forgetting the split
label reconstructs that channel. The seven-label product probability
is floored on $P$ after every multiplication. After summing over designs,
floor the weighted contribution of each multiset to each bin. Transfer
all missing mass to perfect information. All thinnings depend only on
unsigned labels and syndrome, whose joint law is input-independent.

For degradation, use the same integer-ratio calculation to group outcomes
into bins. Pooling keeps the hard sign and forgets the subtype within a bin.
For its true mass $w_j$ and absolute moment $m_j$, accumulate lower
bounds $v_j,h_j$ using $L,H$ and the same downward product and sum
rounding. Zero-$L$ outcomes can be assigned to any bin. Set
$\delta=1-\sum_jv_j$. Since $w_j\le v_j+\delta$, the pooled bias is
at least $h_j/(v_j+\delta)$ whenever $v_j>0$. Keep mass $v_j$ at this
bias rounded down on $D$, and erase the remainder. This proof allows the
fixed grid to change from one depth to the next.

\paragraph{Precision and reproduction.}
The largest raw triple product, $D^3=2^{51}$, needs 52 unsigned bits.
The quartic widens the fourth multiplication and the full product is at
most $D^7=2^{119}$. Transform magnitudes are bounded by $8S$, interpolation
products by $8SD=2^{60}$, and the weighted contribution of a multiset by
$P\cdot30\cdot8S<2^{104}$ before final division. Unsigned 128-bit integers
suffice for the wide products. The supplement provides the integer grids,
all intermediate laws, both exact initializers and a level-by-level
verifier for Table~\ref{tab:ends}. It checks all 64 patterns of repeated
adjacent labels against all $7!$ coordinate permutations. On two small
channels, direct coset enumeration checks both Blackwell directions at
every breakpoint of the integrated posterior quantiles.

\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{9}
\bibitem{steane} A.~Steane, Multiple-particle interference and quantum error correction,
\emph{Proc.\ R.\ Soc.\ A} \textbf{452}, 2551--2577 (1996). \arxiv{quant-ph/9601029}.
\bibitem{english} L.~H.~English, H.~Luo, Y.~Wang, B.~Srivastava, S.~D.~Bartlett, and D.~J.~Williamson,
Duality constrains optimal thresholds in quantum error correction (2026). \arxiv{2607.21160v1}.
\bibitem{poulin} D.~Poulin, Optimal and efficient decoding of concatenated quantum block codes,
\emph{Phys.\ Rev.\ A} \textbf{74}, 052333 (2006). \arxiv{quant-ph/0606126}.
\bibitem{rahn} B.~Rahn, A.~C.~Doherty, and H.~Mabuchi,
Exact performance of concatenated quantum codes,
\emph{Phys.\ Rev.\ A} \textbf{66}, 032304 (2002). \arxiv{quant-ph/0206061}.
\bibitem{tal} I.~Tal and A.~Vardy, How to construct polar codes,
\emph{IEEE Trans.\ Inf.\ Theory} \textbf{59}, 6562--6582 (2013). \arxiv{1105.6164}.
\bibitem{v1} Y.~R.~Pei, Certified bit-flip thresholds for the concatenated
Steane code, version 1.0 (2026).
\href{https://doi.org/10.5281/zenodo.25026623}{doi:10.5281/zenodo.25026623}.
\bibitem{lee} D.~Lee and B.~Yoshida, Randomly monitored quantum codes,
\emph{PRX Quantum} \textbf{7}, 020352 (2026). \arxiv{2402.00145}.
\bibitem{song} X.~Song and R.~Cao, Arithmetic of qudit dimensions governs
erasure correction on the Fano plane and stabilizer-state entanglement
(2026). \arxiv{2610.18905v2}.
\end{thebibliography}
\end{document}